\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=29mm,top=28mm,bottom=29mm,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{26,64,96}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Projective Haefliger structures and the Hurder-Vogt problem in codimension five},
 pdfauthor={Nuutti Kuosa},
 pdfkeywords={Haefliger structure, frame orbit, Pontryagin class, lifting obstruction}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\CP}{\mathbb{CP}}
\newcommand{\Ftwo}{\mathbb{F}_2}
\newcommand{\eps}{\varepsilon}
\newcommand{\fib}{\operatorname{hofib}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Hom}{\operatorname{Hom}}
\title{\vspace{-2em}\bfseries\LARGE Projective Haefliger structures and the\\[3pt]
Hurder--Vogt problem in codimension five}
\author{\href{https://orcid.org/0009-0003-4770-6289}{Nuutti Kuosa}}
\date{\small 21 December 2026}
\begin{document}
\maketitle

\begin{abstract}
We prove that the smooth Hurder--Vogt frame orbit in codimension
five is null-homotopic. In every rank $q$, each oriented real
$q$-plane bundle over a CW complex of dimension at most $q+3$
occurs as the normal bundle of a smooth Haefliger structure.
We construct a cocycle on $\CP^k$ with normal bundle the underlying
real tautological line plus $k-1$ trivial directions. For $k=4$
this supplies the single degree-eight test missing from products of
the classical skeleta in rank five. A finite group of diagonal
matrices accounts for torsion, so the proof applies to the actual
obstruction group without any finiteness assumption. We also obtain
sections on integral homology in a range of degrees in every odd
rank. We use only the classical $(q+1)$-connectivity bound for
the smooth framed Haefliger space.
\end{abstract}

\section{The frame orbit and the first lifting obstruction}\label{intro}

On $\SO(q)\times\R^q$ the graphs $g\mapsto gu$, one for each
$u\in\R^q$, define a foliation near the zero section. The change of
coordinates $(g,u)\mapsto(g,gu)$ takes the product foliation to this
one and rotates the normal frame. Can one join the two germs through
Haefliger structures with the same standard framing at both ends?
This is the Hurder--Vogt question
\cite[Problem 14.3]{Problems}, \cite[Question 9.2]{NY}.

Write $\Gamma_q^{+,\infty}$ for the \'etale groupoid of germs of
orientation-preserving smooth local diffeomorphisms of $\R^q$. Put
\[
 E_q=B\Gamma_q^{+,\infty},\qquad B_q=B\SO(q),\qquad
 \nu_q:E_q\longrightarrow B_q,\qquad F_q=\fib(\nu_q).
\]
Here $\nu_q$ is the normal classifier induced by the derivative,
using $B\GL_q^+(\R)\simeq B_q$. The homotopy fiber records a choice
of frame. Passing to the orientation cover does not change this
fiber, since a frame determines an orientation. The orbit
$\iota_q:\SO(q)\to F_q$ rotates the frame over a fixed point of
$E_q$. Equivalently, it is the connecting map from $\Omega B_q$,
up to the choice of convention for frames.

\begin{theorem}\label{orbit}
The map $\iota_5:\SO(5)\to F_5$ is null-homotopic.
\end{theorem}

This is an ordinary, unstable null-homotopy. The account in
\cite[Question 9.2]{NY} records a positive answer for $q\le4$.
In rank five the criterion of \cite[Theorem 1.1]{Kuosa} requires
$7$-connectivity of $F_5$. The classical $(q+1)$-connectivity
theorem gives $6$-connectivity \cite[Theorem 3.3]{Flat}.
We obtain the extra degree in a principal bundle over a skeleton
and map its total space equivariantly to $F_5$ using the following
lift.

\begin{theorem}\label{lift}
For $q\ge1$, every oriented real $q$-plane bundle on a CW
complex of dimension at most $q+3$ lifts through $\nu_q$. Equivalently,
the inclusion $B_q^{(q+3)}\hookrightarrow B_q$ lifts up to homotopy.
\end{theorem}

\pagebreak[3]
A lift of a bundle means a lift of its classifying map, so the
bundle occurs as the normal bundle of a smooth Haefliger structure.
The classical theorem of Mather and Thurston gives a lift over the
$(q+2)$-skeleton. We show that the first possible obstruction
vanishes without computing its coefficient group $\pi_{q+2}F_q$.

\paragraph{The missing characteristic number.}
On $\CP^2\times\CP^2$ the two tautological lines, regarded as real
planes and supplemented by a trivial line, give the Pontryagin
numbers $(p_1^2,p_2)=(2,1)$. Both plane bundles lift by classical
connectivity. In fact, among degree-eight Pontryagin polynomials
the common rational kernel of all products of the classical skeleta
in rank five is exactly the line spanned by $p_1^2-2p_2$
(Proposition~\ref{kernel}). On $\CP^4$ the tautological line with
three trivial real directions gives $(1,0)$. The key step is to lift
\emph{this bundle in rank five}. Section~\ref{geometry} constructs
the transition germs directly. The determinant of the resulting
two rows is a unit. Section~\ref{obstruction} explains why adjoining
a single space $B((\Z/2)^4)$ suffices to test the obstruction with
arbitrary coefficients.

\paragraph{The general pattern.}
When $q=4d-3\ge5$, precisely one partition of $d$ is missing from
the classical tests in degree $q+3$. The same construction on
$\CP^{2d}$ supplies it. In the other congruence classes of $q$,
the obstruction degree has no rational homology on $B_q$.
Products of the projective examples also give a longer range of
integral homology sections.

\begin{theorem}\label{range}
Let $q\ge3$ be odd and set $D(q)=\lfloor(2q+1)/5\rfloor$.
For $0\le j\le 4D(q)+3$ the homomorphism
\[
 (\nu_q)_*:H_j(E_q;\Z)\longrightarrow H_j(B_q;\Z)
\]
has a right inverse. In the same range $\nu_q^*:H^j(B_q;A)\to
H^j(E_q;A)$ is injective for every constant abelian coefficient
group $A$.
\end{theorem}

The sections are degreewise homomorphisms. In even rank the same
projective tests give a splitting on the subgroup generated by
Pontryagin monomials in weights through $D(q)$
(Corollary~\ref{uniform}). The case of integral cohomology
injectivity alone is classical in \emph{all} degrees. The
Bott--Heitsch theorem already gives it for the oriented Riemannian
classifier \cite[Theorem 3.2]{Riemannian}, which factors through
$\nu_q$. Our use of integral homology keeps track of actual dual
cycles and of orders of torsion elements. This also avoids any
finite-type assumption on $E_q$ when changing coefficients.

\paragraph{The smooth Haefliger--Thurston conjecture.}
A December 2026 manuscript \cite{Smooth} states the full
$2q$-connectivity result. The companion note \cite{Frame} treats
the frame orbit under that hypothesis. Such connectivity would give
the rank-five conclusion immediately by dimension and would give
abstract lifts through dimension $2q+1$. We make no priority claim
for these abstract consequences. The proofs below are independent
of that work. They specify the germs realizing the missing
characteristic numbers and determine exactly which rational tests
are available from products of the classical skeleta.

\paragraph{Reading the rank-five proof.}
After the construction in Section~\ref{geometry}, one needs only
the two cases of Proposition~\ref{rows} in weight two, the torsion
and coefficient arguments in Section~\ref{torsion}, the three maps
in Section~\ref{three} and the orbit argument in
Section~\ref{contract}.

We use CW models for homotopy-theoretic arguments, singular homology
and cohomology, and integral coefficients unless indicated otherwise.
A lift always means a lift up to homotopy. We write $\eps^a$ for a
trivial oriented real $a$-plane bundle.

\pagebreak[3]
\section{A projective Haefliger structure}\label{geometry}

\begin{theorem}\label{projective}
Let $L=\mathcal O(-1)$ be the tautological complex line on $\CP^k$,
where $k\ge2$. The oriented real bundle
$\eps^{k-1}\oplus L_{\R}$ admits a lift through $\nu_{k+1}$.
The transition germs can be chosen to preserve standard volume.
\end{theorem}

A Haefliger cocycle on a numerable cover consists of local maps to transverse
space and compatible germs between their values
\cite[\S\S7--9]{Bott}. A fixed local diffeomorphism supplying the
germs near each point of an overlap ensures continuity in the
\'etale topology. The cocycle gives a classifying map by the nerve
construction, and the derivatives of the germs give its normal
bundle. The local maps need not be submersions. The construction gives a Haefliger structure even at points where
their rank drops.

\subsection{Local transverse coordinates}

For a unit representative $u=(u_0,\ldots,u_k)$ of a line let
$x_j=|u_j|^2$ and $x=(x_1,\ldots,x_k)$. One could try to average
the phases of the nonzero coordinates to choose a local frame.
The changes of arguments in such an average are integer multiples
of the weights. We make the weights functions of the transverse
coordinates, so that those changes define germs.

Fix $0<\delta<1/(k+1)$ and a smooth real function $\rho$ vanishing
on $(-\infty,\delta]$ and positive on $(\delta,\infty)$. For
$Y\in\R^k$ set
\[
 Y_0=1-\sum_{j=1}^kY_j,\qquad
 f_j(Y)=\frac{\rho(Y_j)}{\sum_{r=0}^k\rho(Y_r)}
 \quad(0\le j\le k).
\]
At least one entry is at least $1/(k+1)$, even off the simplex.
Consequently these functions are smooth on all of $\R^k$ and
sum to one there.

At the center of each small coordinate ball $U_a$ retain the indices
$I_a$ for which $x_j\ge3\delta/4$. Shrink the ball so that throughout it
\[
 x_j>\delta/2\quad(j\in I_a),\qquad x_j<\delta\quad(j\notin I_a).
\]
Take a finite subcover by such contractible balls. On $U_a$ choose
a smooth unit section $u_a$ of $L$. For $j\in I_a$ choose smooth
real arguments $t_{aj}$ with
$(u_a)_j=|(u_a)_j|e(t_{aj})$, where $e(t)=\exp(2\pi i t)$.
Every omitted weight vanishes on an open neighborhood of $x$
in the ambient $\R^k$. An index with $x_j=\delta$ is retained.

Set
\[
 h_a=\sum_{j\in I_a} f_j(x)t_{aj},\qquad
 v_a=u_a e(-h_a),\qquad z_a=\overline{(u_a)_k}\,e(h_a).
\]
The product $z_av_a$ is the orthogonal projection of the last
coordinate vector onto the line. In particular $|z_a|^2=x_k$.
Use the local map
\[
 s_a=(x_1,\ldots,x_{k-1},z_a)\in\R^{k-1}\times\C .
\]
Keeping the last coordinate complex saves one real direction, since
its modulus already records $x_k$. No argument of $z_a$ is needed
at its zeros.

\subsection{Transitions as germs on open sets}

Locally on $U_a\cap U_b$ write $u_b=e(c_{ba})u_a$ with $c_{ba}$
real and smooth. For common retained indices put
\[
 n_{ba,j}=t_{bj}-t_{aj}-c_{ba}\in\Z,\qquad
 g_{ba}(Y)=\sum_{j\in I_a\cap I_b}n_{ba,j}f_j(Y).
\]
The integers are constant on a connected neighborhood where
$c_{ba}$ is defined. There $h_b-h_a=c_{ba}+g_{ba}(x)$, so
\begin{equation}\label{frames}
 v_b=e(-g_{ba}(x))v_a,\qquad z_b=e(g_{ba}(x))z_a .
\end{equation}
For $(X,Z)\in\R^{k-1}\times\C$ put $r(X,Z)=(X,|Z|^2)$ and define
\begin{equation}\label{germ}
 T_{ba}(X,Z)=\bigl(X,e(g_{ba}(r(X,Z)))Z\bigr).
\end{equation}
A single representative now satisfies $T_{ba}s_a=s_b$ on that
neighborhood. Since $rT_{ba}=r$, negating the phase gives its
smooth inverse.

The open set
\[
 O_{ab}=\{Y\in\R^k:Y_j<\delta\text{ for all }j\notin I_a\cap I_b\}
\]
contains the values of $x$ on the overlap. This definition includes
$Y_0$ when applicable. On $O_{ab}$ the common weights sum to one.
Changing $c_{ba}$ by an integer $m$ changes $g_{ba}$ by $-m$
there, leaving \eqref{germ} unchanged throughout $r^{-1}(O_{ab})$.

On a triple overlap restrict all three sums to the indices retained
in all three charts. Each discarded weight is identically zero near
$x$. For every remaining $j$ the integer
$n_{cb,j}+n_{ba,j}-n_{ca,j}$ is the same, namely
$-c_{cb}-c_{ba}+c_{ca}$. Hence $g_{cb}+g_{ba}-g_{ca}$ is constant
integral on a neighborhood of $x$. Its inverse image under $r$
is a transverse neighborhood even when $Z=0$. Invariance of $r$
gives $T_{cb}T_{ba}=T_{ca}$ as germs. This proves the cocycle
identity on open sets, including points over the boundary of the
simplex.

\subsection{The derivative bundle}

Write $y_a=s_a(x')$ at a base point $x'$ and $w=(U,V)$ for a transverse
tangent vector. With $\theta=g_{ba}(x)$, the derivative is
\begin{equation}\label{der}
 DT_{ba}|_{y_a}w=
 \bigl(U,e(\theta)\bigl(V+2\pi i z_a\,dg_{ba}|_x(dr_{y_a}w)\bigr)\bigr).
\end{equation}
The factor preceding the rotation is $I+v\alpha$ with
$v=(0,2\pi i z_a)$ and $\alpha=dg_{ba}|_x\circ dr_{y_a}$.
Since
\[
 dr_{y_a}(U,V)=(U,2\operatorname{Re}(\overline{z_a}V)),
 \qquad dr_{y_a}v=0,
\]
its determinant is $1+\alpha(v)=1$. This computation applies at
every transverse point of \eqref{germ}, so the germs preserve
standard volume.

To identify the bundle directly, form the ambient covector
$\beta_a=\sum_{j\in I_a}t_{aj}\,df_j|_x$ at each base point.
On overlaps
\[
 \beta_b-\beta_a=dg_{ba}|_x,
\]
because the common weights sum to one on an open neighborhood
and the term $c_{ba}\sum_j df_j|_x$ vanishes. The local real-linear
maps
\begin{equation}\label{gauge}
 (U,V)\longmapsto
 \bigl(U,v_a\bigl(V-2\pi i z_a\,\beta_a(dr_{y_a}(U,V))\bigr)\bigr)
 \quad\text{into }\R^{k-1}\oplus L_{x'}
\end{equation}
are orientation-preserving isomorphisms by the same determinant
calculation. Differentiating $rT_{ba}=r$ gives
$dr_{y_b}DT_{ba}|_{y_a}=dr_{y_a}$. Substituting \eqref{der} into
the $b$-chart formula in \eqref{gauge} therefore replaces
$\beta_b$ by $\beta_b-dg_{ba}|_x=\beta_a$, while \eqref{frames}
cancels the rotation. Thus the maps agree under the derivative
transitions. This identifies the normal bundle with
$\eps^{k-1}\oplus L_{\R}$, including along $z_a=0$, and proves
Theorem~\ref{projective}. \hfill$\square$

\section{Integral evaluations and the classical skeleta}\label{tests}

Fix $q\ge2$ and $1\le d\le n=\lfloor q/2\rfloor$. For a partition
$\lambda=(\lambda_1,\ldots,\lambda_l)$ of $d$ write $\ell(\lambda)=l$.
Two sums of ranks will enter the comparison,
\[
 c(\lambda)=2d+\#\{i:\lambda_i\ge2\},\qquad
 h(\lambda)=4d-2\ell(\lambda).
\]
The first comes from Theorem~\ref{projective} and a rank-two
construction. The second comes from the dimension of each skeleton
provided by classical connectivity.

\subsection{Dual cycles}

Let $m_\mu$ be the sum of the distinct monomials in $n$ variables
whose exponents are the parts of $\mu$ padded with zeros, in all
orders. Express it in the elementary symmetric polynomials
$\sigma_j$, then replace $\sigma_j$ by the universal Pontryagin
class $p_j$ to obtain $m_\mu(p)$. Both the $m_\mu$ and the products
$\prod_i\sigma_{\mu_i}$, for $\mu\vdash d$, are integral bases in
weight $d$ by the fundamental theorem of symmetric polynomials.
In particular the change of basis is unimodular. In weight two
\[
 m_{(2)}(p)=p_1^2-2p_2,\qquad m_{(1,1)}(p)=p_2 .
\]

\begin{proposition}\label{rows}
For each $\lambda\vdash d$ with $c(\lambda)\le q$ there is a map
\[
 b_\lambda:M_\lambda=\prod_{i=1}^{l}\CP^{2\lambda_i}
       \longrightarrow E_q
\]
such that, with the complex orientations, for every $\mu\vdash d$
\begin{equation}\label{pair}
 \big\langle \nu_q^*m_\mu(p),(b_\lambda)_*[M_\lambda]\big\rangle
 =\delta_{\lambda\mu}.
\end{equation}
In particular the indicated pullbacks with $c(\mu)\le q$ span a
free direct summand of $H^{4d}(E_q;\Z)$.
\end{proposition}

\begin{proof}
Write $L_i$ for the tautological line from the $i$th factor.
For $\lambda_i=1$ the bundle $(L_i)_{\R}$ over $\CP^2$ lifts in
rank two. Indeed $F_2$ is $3$-connected, which suffices for lifting
over every cell of a four-dimensional complex. For $\lambda_i\ge2$
apply Theorem~\ref{projective} with $k=2\lambda_i$, using rank
$2\lambda_i+1$. The sum of the ranks is $c(\lambda)$. Take products
of germs and append trivial coordinates to reach rank $q$. The
local representatives have block diagonal derivatives. Equivalently
one can use the classifying maps induced by products of groupoids.
The resulting normal bundle is
\begin{equation}\label{bundletest}
 \xi_\lambda=\bigoplus_{i=1}^{l}(L_i)_{\R}
                     \oplus\eps^{q-2l}.
\end{equation}

Put $a_i=c_1(L_i)$. Complexification gives line pairs with Chern
roots $a_i,-a_i$ and trivial summands. Hence
$p(\xi_\lambda)=\prod_i(1+a_i^2)$ directly from the definition
of Pontryagin classes. In particular this computation needs no
integral Whitney formula for general real bundles with torsion.
Evaluate $m_\mu$ on $a_1^2,\ldots,a_l^2$ and zeros. In
\[
 H^*(M_\lambda;\Z)=\bigotimes_i\Z[a_i]/(a_i^{2\lambda_i+1})
\]
a term of degree $4d$ survives only if its exponent in $a_i$ is
$2\lambda_i$ for every $i$. Such a term occurs once for $\mu=\lambda$
and never otherwise. Each $a_i$ is the negative of the hyperplane
class, and all these exponents are even. This proves \eqref{pair}.
Evaluation on the cycles gives a left inverse on the selected
classes.
\end{proof}

\begin{corollary}\label{uniform}
For $1\le d\le D(q)=\lfloor(2q+1)/5\rfloor$ the pullback by
$\nu_q$ is split injective on the subgroup of $H^{4d}(B_q;\Z)$
generated by Pontryagin monomials. The pulled-back monomials are
linearly independent over every field after change of coefficients.
\end{corollary}

\begin{proof}
The maximum number of parts of size at least two is $\lfloor d/2\rfloor$,
attained using twos and a final part of size one if $d$ is odd. Thus all rows occur when
\[
 2d+\lfloor d/2\rfloor=\lfloor5d/2\rfloor\le q
 \quad\Longleftrightarrow\quad 5d\le2q+1.
\]
We have $D(q)\le\lfloor q/2\rfloor$ for $q\ge2$. Apply
\eqref{pair} and the integral change of basis, then evaluate the
same cycles with field coefficients.
\end{proof}

This bound is exact for the specified choice of ranks of the factors.
It is a sufficient bound for injectivity. In even rank $q=2n$ we
have $p_n=e_{2n}^2$, with $e_{2n}$ the Euler class. The corollary
does not address the additional terms involving odd powers of
$e_{2n}$.

\subsection{What products of classical skeleta detect}

Consider all products $\prod_i B_{q_i}^{(q_i+2)}$ with
$\sum_i q_i\le q$. On each take the external sum of the restricted
universal bundles and enough trivial directions to reach rank $q$.
Each summand lifts by classical connectivity. We call the resulting
maps to $B_q$ the \emph{classical tests}. We allow arbitrary pullbacks
of these maps. Their common kernel means the intersection of the
kernels of the cohomology pullbacks.

\begin{proposition}\label{kernel}
In the space of rational Pontryagin polynomials of weight $d$ the
common kernel of the classical tests is
\[
 \operatorname{span}_{\Q}\{m_\lambda(p):h(\lambda)>q\}.
\]
For every remaining $\lambda$ the tests include an integral
evaluation as in \eqref{pair}.
\end{proposition}

\begin{proof}
Under a direct sum, the rational Whitney formula joins the lists
of formal squared roots, with any necessary zero entries. Thus a
term of $m_\lambda$ distributes its positive exponents among the
factors. Grouping by their assignment gives products of monomial
symmetric polynomials on the individual factors. If a nonempty
group has weight $d_i$ on factor $i$, its degree requires
$4d_i\le q_i+2$. There are at most $\ell(\lambda)$ nonempty groups.
Summing gives $4d-2\ell(\lambda)\le q$ for any surviving term.

Conversely, if $h(\lambda)\le q$, take $q_i=4\lambda_i-2$ and the
bundle $(L_i)_{\R}\oplus\eps^{q_i-2}$ on $\CP^{2\lambda_i}$.
Its classifying map factors up to homotopy through
$B_{q_i}^{(q_i+2)}$ by cellular approximation. After taking the
external sum and padding, we obtain \eqref{bundletest}. The integral
calculation in \eqref{pair} isolates exactly the chosen coefficient.
\end{proof}

Term by term $c(\lambda)\le h(\lambda)$, with equality only if all
parts are one. In particular the single part $(d)$, for $d\ge2$,
uses rank $2d+1$ in the projective construction and rank $4d-2$
in the classical test. The kernel formula concerns the
$m_\lambda(p)$ basis. For instance, $h((2))=6$, yet in rank five the
classical product $\CP^2\times\CP^2$ evaluates $p_2$ to one.

\subsection{Comparison with Pontryagin monomials}

The product argument in Hurder's independence theorem
\cite[Theorem 2.2]{Rigid} uses the columns $p_\rho=\prod_i p_{\rho_i}$
satisfying $h(\rho)\le q$. The number of these columns is exactly
the dimension detected by the classical tests. In fact they give
a rational basis modulo the kernel in Proposition~\ref{kernel}.

To see this directly, write $P_j=m_{(j)}$ for the power sum
and $P_\rho=\prod_iP_{\rho_i}$. In the expansion of $P_\rho$,
assigning distinct variables to all parts gives
$\bigl(\prod_j a_j!\bigr)m_\rho$, where $a_j$ counts parts equal
to $j$. Reusing a variable gives terms of strictly smaller length.
By Proposition~\ref{kernel}, the excluded partitions are exactly
those of length below $(4d-q)/2$. Triangularity therefore gives a
basis of the quotient over $\Q$ from the $P_\rho$ of allowed length.
Newton's identities express $\sigma_j$ as $(-1)^{j-1}P_j/j$
plus products of at least two power sums. Passing from $P_\rho$
to $\prod_i\sigma_{\rho_i}$ is thus triangular in the other
direction, with nonzero diagonal and only longer terms added.
All those longer terms are still allowed. This proves the basis
assertion and explains the precise sense in which the number of
columns is maximal for the classical tests.

\begin{proposition}\label{columns}
The projective rows in Proposition~\ref{rows} detect the rational
span of the $p_\rho$ with $h(\rho)\le q$. If $q\ge2d+1$, their evaluation matrix on the
indicated columns has a unimodular maximal minor.
\end{proposition}

\begin{proof}
Let $\rho'$ be the conjugate partition. The number of parts of
$\rho'$ at least two is $\rho_2$, taken to be zero when absent.
For $\rho\ne(1^d)$ we have
\[
 h(\rho)-c(\rho')=2\sum_i(\rho_i-1)-\rho_2\ge1 .
\]
For $\rho_2\le1$ the first part contributes at least two before
subtraction. For $\rho_2\ge2$ the first two contribute at least
$4(\rho_2-1)$. For $\rho=(1^d)$ the row $(d)$ costs at most $2d+1$.
Thus for $q\ge2d+1$ all required conjugate rows are available.

In $\prod_i\sigma_{\rho_i}$ the coefficient at the ordered exponent
vector $\lambda$ counts zero-one matrices with row sums $\rho_i$
and column sums $\lambda_j$. The first $s$ columns have at most
$\sum_i\min(s,\rho_i)=\sum_{j\le s}\rho'_j$ ones. Consequently
$\lambda$ is dominated by $\rho'$. Equality for all $s$ forces
row $i$ to occupy its first $\rho_i$ positions, so the coefficient
at $\rho'$ is one. Ordering the selected rows by a linear extension
of decreasing dominance and the columns by their conjugates gives
a unitriangular matrix. At $q=2d$ the only eligible column is
$p_1^d$ and the only available row is $(1^d)$. Its value is $d!$,
which suffices over $\Q$.
\end{proof}

\section{Integral homology and arbitrary coefficients}\label{torsion}

The projective cycles control a free quotient of integral homology.
To use the universal coefficient theorem we must also control torsion
one degree lower. Throughout this section $q\ge2$ and $B=B_q$.
Write $T_j$ for the torsion subgroup of $H_j(B;\Z)$.

\subsection{The torsion section}

The oriented Grassmannian model of $B$ has finite type, as can be
seen by lifting cells of the Grassmannian model of $B\mathrm O(q)$
to the orientation cover. We use the classical calculations
\[
 \begin{split}
 H^*(B;\Ftwo)&=\Ftwo[w_2,\ldots,w_q],\\
 H^*(B;\Q)&=
 \begin{cases}
   \Q[p_1,\ldots,p_n] & q=2n+1,\\
   \Q[p_1,\ldots,p_{n-1},e_{2n}] & q=2n .
 \end{cases}
 \end{split}
\]
In both parities all torsion in $H^*(B;\Z)$ is killed by two.
See \cite[Chs.~6--7 and the beginning of Ch.~9]{BCM}, in particular
the calculation of the Bockstein spectral sequence and the exclusion
of odd torsion. By the integral universal coefficient theorem,
$\Ext^1_{\Z}(H_j(B;\Z),\Z)$ embeds in $H^{j+1}(B;\Z)$.
Finite generation identifies this Ext group noncanonically with
$T_j$. Thus $2T_j=0$.

\begin{lemma}\label{signs}
Let $V\subset\SO(q)$ be the group of diagonal sign matrices of
determinant one and $a_V:BV\to B$ its classifying map. This map
lifts through $\nu_q$. For every $j$ there is a homomorphism
$s_{T,j}:T_j\to H_j(BV;\Z)$ whose composite with $(a_V)_*$ is
the inclusion of $T_j$.
\end{lemma}

\begin{proof}
The finite group $V$ acts by linear germs fixing the origin, giving
the lift. Write $t_i$ for the degree-one classes of the line
characters. The restriction
\[
 H^*(B;\Ftwo)\longrightarrow
 H^*(BV;\Ftwo)=\Ftwo[t_1,\ldots,t_q]/(t_1+\cdots+t_q)
\]
sends $w_i$ to $\sigma_i(t_1,\ldots,t_q)$ and is injective.
Indeed, if $P(\sigma_2,\ldots,\sigma_q)=\sigma_1 Q$ in the full
polynomial ring, permuting variables and cancelling $\sigma_1$
shows that $Q$ is symmetric. Expressing $Q$ in the independent
elementary symmetric polynomials and setting $\sigma_1=0$ gives
$P=0$.

It follows by field duality that $(a_V)_*$ is surjective in mod
two homology. The connecting homomorphism
\[
 \beta:H_{j+1}(B;\Ftwo)\longrightarrow H_j(B;\Z)
\]
for $0\to\Z\xrightarrow{2}\Z\to\Ftwo\to0$ has image $T_j$.
For each element of an $\Ftwo$-basis of $T_j$, take a preimage
under $\beta$, lift it to $H_{j+1}(BV;\Ftwo)$ and apply the
connecting homomorphism there. Naturality gives the prescribed
image. The chosen lift is killed by two, so the choices extend
to a homomorphism on $T_j$.
\end{proof}

\subsection{Free generators and the coefficient step}

Let $a:X\to B$. Suppose the
rank of $H_j(B;\Z)/T_j$ is $s$ and that $s$ cycles from $X$ pair
unimodularly after applying $a_*$ with $s$ integral classes on $B$.
Their images give a basis modulo torsion. Indeed evaluation gives
a surjection from the free quotient to $\Z^s$ which is an
isomorphism by equality of ranks. If $T_j$ also has a section
$s_T$ along $a_*$, we obtain a section on $H_j(B;\Z)$. Explicitly,
let $u$ send the basis in the quotient to the original cycles in
$H_j(X;\Z)$. For $z\in H_j(B;\Z)$ with image $\bar z$ in the
quotient, use
\begin{equation}\label{sectionformula}
 z\longmapsto u(\bar z)+s_T\bigl(z-a_*u(\bar z)\bigr).
\end{equation}

\begin{lemma}\label{uct}
If $a_*$ is surjective on integral $H_j$ and has a right inverse on
integral $H_{j-1}$, then $a^*:H^j(B;A)\to H^j(X;A)$ is injective
for every abelian group $A$, for $j\ge1$.
\end{lemma}

\begin{proof}
Apply the natural universal coefficient sequence for $Y=B,X$,
\[
 0\longrightarrow\Ext^1_{\Z}(H_{j-1}(Y;\Z),A)
 \longrightarrow H^j(Y;A)
 \longrightarrow\Hom_{\Z}(H_j(Y;\Z),A)\longrightarrow0 .
\]
Surjectivity gives injectivity on the Hom term. The right inverse
in degree $j-1$ gives injectivity on the Ext term by contravariance.
Exactness proves the assertion without choosing a splitting of
the sequence.
\end{proof}

The order-preserving lifts in Lemma~\ref{signs} matter here.
The inclusion $\mathbb{RP}^1\to\mathbb{RP}^2$ surjects on integral homology in
degrees one and two, but kills the nonzero integral cohomology class
in degree two under pullback.

\begin{proof}[Proof of Theorem~\ref{range}]
Let $q=2n+1$. In positive degrees the only free homology to account
for is in degrees $4d$. For $1\le d\le D(q)\le n$, its rank is
the number of partitions of $d$, by the rational ring calculation.
Proposition~\ref{rows} and Corollary~\ref{uniform} give the entire
identity matrix in these degrees. Use \eqref{sectionformula} for
$a=\nu_q$, taking $s_T$ from Lemma~\ref{signs} followed by the
lift to $E_q$. In the remaining positive degrees through $4D(q)+3$
the torsion section suffices. Degree zero uses a point. Now apply
Lemma~\ref{uct}.
\end{proof}

For $q=5$ and $7$ the upper degrees are respectively $11$ and $15$.
In particular these two ranks include every even degree through
$2q$ with real coefficients in \cite[Problem 14.5]{Problems}.
We discuss regularity in Section~\ref{change}.

\section{Vanishing of the first obstruction}\label{obstruction}

Replace $\nu_q$ by a fibration. For $q\ge2$ its fiber is
$(q+1)$-connected, so the first possible obstruction to a section is
\begin{equation}\label{ob}
 o_q\in H^{q+3}(B_q;\pi_{q+2}F_q).
\end{equation}
The coefficients are constant since $B_q$ is simply connected.
A section exists on the $(q+2)$-skeleton. Two such sections agree
up to vertical homotopy on the $(q+1)$-skeleton, and changing the
extension over the $(q+2)$-cells changes the obstruction cocycle
by a coboundary. Equivalently, \eqref{ob} classifies the first
potentially nontrivial relative Postnikov stage, with fiber
$K(\pi_{q+2}F_q,q+2)$ \cite[\S4.3, pp.~418--419]{Hatcher}.
In particular the class is natural and vanishes on every space
whose map to $B_q$ lifts. Taking the pullback along the fibration
itself and using its diagonal section gives $\nu_q^*o_q=0$.

\subsection{Three spaces suffice in rank five}\label{three}

Theorem~\ref{range} applies in degree eight with $A=\pi_7F_5$.
For clarity we give a direct proof requiring just two projective
manifolds and the sign group. Put $B=B_5$ and consider
\[
 X=BV\ \sqcup\ \CP^4\ \sqcup\ (\CP^2\times\CP^2),
 \qquad a:X\longrightarrow B ,
\]
where $V\cong(\Z/2)^4$ and $a$ restricts to $a_V$,
$\nu_5 b_{(2)}$ and $\nu_5 b_{(1,1)}$, respectively.
Each of the three maps lifts. The first uses germs of rotations,
the second Theorem~\ref{projective} and the third only the
$3$-connectivity of $F_2$.

On the two manifolds the evaluations for their normal bundles are
\[
 \begin{array}{c|rr|r}
    & p_1^2 & p_2 & p_1^2-2p_2\\ \hline
 \CP^4                  & 1 & 0 & 1\\
 \CP^2\times\CP^2       & 2 & 1 & 0
 \end{array}
\]
by \eqref{bundletest}. The table uses the specified normal bundles. The first two columns
form a matrix of determinant one. Since $H_8(B;\Q)$ has dimension
two, the two images form a basis modulo torsion. Lemma~\ref{signs}
lifts the torsion in degrees seven and eight, and $H_7(B;\Q)=0$.
Formula~\eqref{sectionformula} and Lemma~\ref{uct} now give
\begin{equation}\label{threeeq}
 a^*:H^8(B;A)\longrightarrow H^8(X;A)
 \quad\text{injective for every abelian group }A .
\end{equation}

One can see the two torsion contributions explicitly. Write
$H_i(B;\Z)\cong\Z^{r_i}\oplus(\Z/2)^{t_i}$.
Counting monomials in $w_2,w_3,w_4,w_5$ and using
$b_i=\dim_{\Ftwo}H^i(B;\Ftwo)=r_i+t_i+t_{i-1}$ with $t_{-1}=0$
gives
\[
 \begin{array}{c|rrrrrrrrr}
 i   &0&1&2&3&4&5&6&7&8\\ \hline
 b_i &1&0&1&1&2&2&3&3&5\\
 r_i &1&0&0&0&1&0&0&0&2\\
 t_i &0&0&1&0&1&1&2&1&2
 \end{array}
\]
and hence $H_7(B;\Z)\cong\Z/2$ and
$H_8(B;\Z)\cong\Z^2\oplus(\Z/2)^2$. After choices of generators
the coefficient sequence is
\[
 0\longrightarrow A/2A\longrightarrow H^8(B;A)
 \longrightarrow A^2\oplus A[2]^2\longrightarrow0,
 \qquad A[2]=\{a\in A:2a=0\}.
\]
The projective numbers alone would leave both $A/2A$ and
$A[2]^2$ unaccounted for. With $A=\pi_7F_5$, the three lifts give
$a^*o_5=0$, so \eqref{threeeq} forces $o_5=0$. All further
obstructions have degree at least nine. In particular we have a lift
\begin{equation}\label{ell}
 \ell:B_5^{(8)}\longrightarrow E_5,\qquad
 \nu_5\ell\simeq \bigl(B_5^{(8)}\hookrightarrow B_5\bigr).
\end{equation}
This completes the lifting argument needed for Theorem~\ref{orbit}.

\paragraph{Why the smooth category matters.}
The $\CP^4$ test cannot be realized by a Riemannian Haefliger
structure of rank five. Pasternack vanishing
\cite[Theorem 3.1]{Riemannian} kills real normal classes above
degree five in that category, whereas the test evaluates $p_1^2$
to one. The example also shows why all-degree integral cohomology
injectivity in the Riemannian category would not by itself
supply the evaluations used here.

\subsection{One additional test in the exceptional congruence class}

\begin{proof}[Proof of Theorem~\ref{lift}]
The case $q=1$ follows from the contractibility of $B_1$.
Let $q\ge2$ and $j=q+3$. By Lemma~\ref{signs}, the torsion in both
$H_{j-1}(B_q;\Z)$ and $H_j(B_q;\Z)$ has a section along $\nu_q$.
In degree $j-1$ we can also lift any free generators, since the
$(j-1)$-skeleton surjects on homology in that degree and admits a
lift by classical connectivity. Combining the choices gives a right
inverse on $H_{j-1}$.

We need surjectivity on $H_j$. If $q$ is even then $j$ is odd, and
the rational cohomology ring of $B_q$ has only even degrees.
If $q\equiv3\pmod4$ then $j\equiv2\pmod4$, and all the rational
generators have degrees divisible by four. Thus in either case the
torsion section suffices.

Suppose $q=4d-3$ with $d\ge2$, so $j=4d$. We have
$d\le\lfloor q/2\rfloor$. For every partition of $d$ with at least
two parts,
\[
 h(\lambda)=4d-2\ell(\lambda)\le4d-4<q .
\]
Proposition~\ref{kernel} gives integral unit rows for all these
partitions. The sole remaining partition $(d)$ has $h((d))=q+1$.
Its row is supplied by Theorem~\ref{projective} on $\CP^{2d}$,
since $2d+1\le4d-3$. The full matrix \eqref{pair} now accounts for
the free quotient of $H_j$ by the rational ring calculation.
Together with the torsion section this gives the desired
surjectivity.

Lemma~\ref{uct} with $A=\pi_{q+2}F_q$ and $\nu_q^*o_q=0$ imply
$o_q=0$. Restricting to the $(q+3)$-skeleton leaves no further
obstructions. Cellular approximation of a classifying map gives
the assertion for arbitrary CW complexes of the stated dimension.
Conversely, applying that assertion to the restricted universal
bundle gives the skeletal lift.
\end{proof}

\section{Contracting the frame orbit}\label{contract}

We now use the lift \eqref{ell}. Let $G=\SO(5)$ and
$H=\Sp(1)\subset G$, where a unit quaternion acts by left
multiplication on the first summand of $\HH\oplus\R$.
All actions on principal bundles below are right actions.

\begin{lemma}\label{equivariant}
Let $Y$ be a $7$-connected right $H$-space. Every right
$H$-equivariant map $G\to Y$, with $H$ acting on $G$ by right
multiplication, is ordinarily null-homotopic.
\end{lemma}

\begin{proof}
A principal $H$-bundle over an $m$-dimensional CW complex can be
built over the cells using trivializations on the characteristic
disks. To extend an equivariant map over $D^r\times H$ it suffices
to fill the boundary map at $1\in H$ and then send $(u,h)$ to
$f(u)h$ for the chosen filling $f$. Thus a $c$-connected target
allows existence when $m\le c+1$ and uniqueness up to equivariant
homotopy when $m\le c$. For uniqueness apply the same construction
to the cylinder relative to its two ends.

The compact manifold $G/H$ has dimension $10-3=7$. Give the unit
sphere $S^7\subset\HH^2$ the free right action by scalars.
Its $6$-connectivity gives an $H$-map $G\to S^7$. Since
$S^7/H=\mathbb{HP}^1\cong S^4$, there is also an $H$-map $S^7\to Y$.
Their composite
\[
 G\longrightarrow S^7\longrightarrow Y
\]
is equivariantly homotopic to the given map, since the relative
cells over the cylinder of $G/H$ have dimension at most eight.
Finally $S^7\to Y$ is ordinarily null because $\pi_7Y=0$.
Only this last step forgets the action.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{orbit}]
Take the universal principal bundle $EG\to B_5=BG$ and let
$i:B_5^{(8)}\hookrightarrow B_5$ be the inclusion. Consider the
two total spaces
\[
 P=i^*EG,\qquad \widetilde F=\nu_5^*EG .
\]
They model the homotopy fibers of $i$ and $\nu_5$, respectively.
By relative cellular approximation $i$ is $8$-connected. Therefore
$P$ is $7$-connected. The homotopy in \eqref{ell} induces an
isomorphism of principal bundles $P\cong\ell^*\widetilde F$ and
thus a right $G$-map $u:P\to\widetilde F$.

For $p\in P$ the orbit $g\mapsto pg$ is an $H$-map. Apply
Lemma~\ref{equivariant} with $Y=P$ and postcompose its ordinary
null-homotopy with $u$. This contracts the orbit
$g\mapsto u(p)g$ in $\widetilde F$. A path in the connected space
$\widetilde F$ between any two choices of starting point gives a
homotopy of their orbits by right translation.

For completeness, compare this model with the connecting map.
Choose $e_0\in EG$ over the basepoint and a contraction of $EG$
to $e_0$ fixing that point in a well-pointed model. Projecting
contraction paths gives a map over $BG$ to the path space of paths
ending at the basepoint, evaluated at their start. Both total spaces
are contractible. The map on fibers is the equivalence
$G\simeq\Omega BG$ given by projecting the paths from $e_0g$ to
$e_0$, by the homotopy exact sequences and CW type. Pulling this
comparison back along $\nu_5$ identifies the orbit with the inclusion
of loops in the path model of the homotopy fiber, up to convention
on inversion. This proves nullity of $\iota_5$. Based nullity follows
as well, since $G$ is well pointed and $F_5$ is simply connected.
\end{proof}

\subsection{Consequences and regularity}\label{change}

Write $E_q^r,F_q^r,\nu_q^r$ for the corresponding objects for
orientation-preserving $C^r$ germs. For every integer $r\ge1$ the
inclusion of smooth germs is continuous for the \'etale topologies.
Indeed, a representative of a $C^r$ germ equal to a smooth germ
agrees locally with a smooth representative. The induced map
$j_r:E_q\to E_q^r$ satisfies $\nu_q^r j_r\simeq\nu_q$ and induces
a map on homotopy fibers compatible with the connecting maps.
Thus the lifts, homology sections and null-homotopy transfer by
composition. Cohomology injectivity transfers by functoriality.

\begin{corollary}\label{loops}
For $r=1,2,\ldots,\infty$ there is a homotopy equivalence of spaces
\[
 \Omega E_5^r\simeq\SO(5)\times\Omega F_5^r .
\]
The orbit induces zero on reduced homology with any constant
coefficients. Its composite with any map $S^7\to\SO(5)$ extends
over $D^8$.
\end{corollary}

\begin{proof}
The homotopy fiber of the connecting map $\SO(5)\to F_5^r$ is
$\Omega E_5^r$. Use the splitting of the homotopy fiber of a based
null map. The remaining assertions follow directly from the
null-homotopy.
\end{proof}

These are the rank-five conclusions of
\cite[Problems 14.3 and 14.6--14.8]{Problems}. The proof gives an
ordinary homotopy of classifying maps. It supplies neither an
equivariant contraction nor an explicit integrable homotopy of the
kind sought in Problem 14.4. Theorem~\ref{lift} alone gives no
corresponding orbit assertion in arbitrary rank.

\end{document}